\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=160mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array,tabularx,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{hyperref}
\definecolor{sea}{HTML}{13536F}
\definecolor{rust}{HTML}{963D16}
\definecolor{pale}{HTML}{E8F1F3}
\hypersetup{colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
pdftitle={Localization of affine Springer homology without purity},pdfauthor={Eren Ercan}}
\newcommand{\C}{\mathbb C}

\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\LL}{\mathcal L}

\newcommand{\m}{\mathfrak m}
\newcommand{\p}{\mathfrak p}
\newcommand{\Tor}{\operatorname{Tor}}

\newcommand{\pd}{\operatorname{pd}}

\newcommand{\GL}{\mathrm{GL}}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\gr}{\operatorname{gr}}
\newcommand{\linkto}[2]{\hyperref[#1]{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{thm}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\newtheorem{cor}[lemma]{Corollary}
\numberwithin{equation}{section}
\microtypesetup{expansion=false}
\newcommand{\Z}{\mathbb Z}
\newcommand{\K}{\mathcal K}
\newcommand{\J}{\overline J}
\newcommand{\Pa}{\mathcal P}
\newcommand{\Pc}{\mathcal D}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\supp}{\operatorname{Supp}}

\newcommand{\pr}{\operatorname{pr}}

\newcommand{\res}[3]{\hyperref[#1]{#2}\enspace\hyperref[#3]{proof}}
\definecolor{ochre}{HTML}{B5491F}
\definecolor{pine}{HTML}{006856}
\title[Localization of affine Springer homology]{Localization of affine Springer homology without purity}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{28 December 2026}
\hypersetup{pdftitle={Localization of affine Springer homology without purity},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
For $\GL_n$ over $\C((z))$ we embed the shifted homology of each product of branch fibres into affine Springer homology. The map becomes an isomorphism after inverting differences of translations between blocks. This gives the localized comparison of Goresky, Kottwitz and MacPherson in split type A without purity and extends the factorization to ramified branches. In shifted equivariant Borel--Moore homology we construct the reverse transfer before inversion. Gluing over all partitions gives a filtration with finite-dimensional contributions per block index. For split branches the Euler characteristic of the one-block quotient counts spanning trees weighted by intersection numbers. We prove localization by a relative compactified Jacobian formula for arbitrary complex characters of the translation lattice.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\begin{center}
{\small\scshape Results and proofs}\par\smallskip
\small
\renewcommand{\arraystretch}{1.24}
\begin{tabularx}{\linewidth}{@{}p{.285\linewidth} X l@{}}
\toprule
Setting&Conclusion&Result\\\midrule
Plane curve branches&Injection and localization, with weights and torus action&\res{a}{A}{pa}\\
Any complex character&Relative cohomology on the factorization locus&\res{b}{B}{pb}\\
A partition of the branches&Transfer before inversion in shifted homology&\res{t}{C}{pt}\\
Homology of subcurves&Translation support by degree and weight&\res{w}{D}{pw}\\
All partitions&Finite quotients and the split spanning tree formula&\res{f}{E}{pf}\\
Split integral diagonals&Comparison with pair ideals and a finite module test&\res{e}{F}{pe}\\
Weights of the quotient&Hilbert series by partition inversion under comparison&\res{hilb}{G}{ph}\\
\bottomrule
\end{tabularx}
\end{center}

\section{Separating branches}\label{intro}
A stable lattice can couple different eigenspaces. Goresky, Kottwitz and MacPherson separate groups of eigenspaces in homology under purity on both sides \cite[\S10]{GKM}. We do so by moving the intersections of branches to distinct points. Each contributes a projective line. This construction carries individual classes, including odd classes, into the full fibre.

Let $F(z,Y)$ be a monic separable polynomial over $\C((z))$ with coefficients in $\C[[z]]$. Write
\[
 O=\C[[z]][Y]/F \ \subset\ \widetilde O=\bigoplus_{i=1}^r\C[[u_i]]
 \ \subset\ E=\bigoplus_{i=1}^r\C((u_i)).
\]
The middle term is the normalization. The indices label the irreducible branches, with $z=u_i^{e_i}$. The affine Springer fibre $X$ consists of the fractional $O$-ideals in $E$, with the reduced structure. Indeed $Y$ acts with characteristic polynomial $F$, and stability under $Y$ is precisely the ideal condition. We take homology over $\C$ by direct limit over projective lattice bounds.

For a partition $\Pa$ of the branches, let $O_B$ be the image of $O$ on the branches in $B\in\Pa$. Put $X_\Pa=\prod_B X_B$ for the corresponding product of fibres. Write $d_{ij}$ for the intersection number of two different branches, zero at different points. In the split case with eigenvalues $a_i$ this is $\ord_z(a_i-a_j)$. Set
\[
 \Lambda=\C[x_1^{\pm1},\ldots,x_r^{\pm1}],\qquad
 T=(\C^\times)^r,\qquad S=\C[y_1,\ldots,y_r].
\]
Here $x_i$ multiplies the $i$th factor by $u_i$, $T$ scales the factors, and $y_i$ is the first Chern class of the $i$th character. Write $i\mid j$ for $i<j$ in different blocks, and put
\begin{equation}\label{cf}
 h=\sum_{i\mid j}d_{ij},\qquad Q=\prod_{i\mid j}(x_i-x_j)^{d_{ij}},
 \qquad \Delta=\prod_{i\mid j}(y_i-y_j)^{d_{ij}}.
\end{equation}
The length of $(\bigoplus_B O_B)/O$ is $h$, by adjoining one factor at a time and taking the quotient by the sum of the two defining ideals.

\begin{thm}\label{a}
There is a $\Lambda$-linear injection, defined before localization,
\[
 s_\Pa:\ H_k(X_\Pa)(h)\longrightarrow H_{k+2h}(X).
\]
It is an isomorphism over $\Lambda[1/Q]$ and respects mixed Hodge structures. It has the same properties in $T$-equivariant homology, with $S$-linear action by cap product, in both the ordinary Borel and the shifted Borel--Moore conventions. The injections compose under refinement.
\end{thm}

Here $\C(1)$ has weight $-2$. The two equivariant conventions use ordinary homology over the finite bases $(\PP^N)^r$ and its version shifted down by twice the base dimension with the compensating twist. In the second convention $y_i$ has degree $-2$, and a point gives $S$. We use the unshifted convention when comparing with \cite{GKM}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth, font=\small]
\fill[pale!65,rounded corners=3pt] (0,0) rectangle (15.25,5.38);
\node[sea] at (2.56,4.99) {Two branches of contact $2$};
\node[sea] at (8.03,4.99) {Two transverse nodes};
\node[sea] at (12.95,4.99) {One factor per node};
\foreach \x in {2.5,8.05}{
 \draw[->,black!40] (\x-2.08,2.26)--(\x+2.13,2.26) node[right] {$z$};
 \draw[->,black!40] (\x,1.62)--(\x,4.5);
 \draw[sea,very thick] (\x-1.94,2.26)--(\x+1.94,2.26);
}
\draw[ochre,line width=1.2pt,domain=-1.58:1.58,samples=61] plot ({2.5+\x},{2.26+.825*\x*\x});
\draw[ochre,line width=1.2pt,domain=-1.77:1.77,samples=61] plot ({8.05+\x},{1.58+.825*\x*\x});
\draw[pine,->,thick] (4.73,3.5)--node[above]{$-t$}(5.86,3.5);
\fill[white,draw=black,thick] (2.5,2.26) circle (2.5pt);
\foreach \x in {7.142,8.958}{\fill[black] (\x,2.26) circle (2.2pt);}
\node at (2.5,1.18) {$Y_i=0,\quad Y_j=z^2$};
\node at (8.05,1.18) {$z=-\sqrt t,\ +\sqrt t$};
\draw[sea!70,thick,fill=white] (12.98,3.21) ellipse (1.51 and .89);
\draw[sea,densely dashed] (11.47,3.21) arc (180:0:1.51 and .28);
\draw[sea] (11.47,3.21) arc (180:360:1.51 and .28);
\node at (12.98,3.73) {$\PP^1$};
\fill[ochre] (11.47,3.21) circle (2.5pt);
\fill[sea] (14.49,3.21) circle (2.5pt);
\node[ochre] at (11.45,2.68) {$e_j$};
\node[sea] at (14.52,2.68) {$e_i$};
\node at (12.98,1.88) {$[e_j]-[e_i]$};
\node at (12.98,1.16) {$x_i-x_j$};
\draw[black!25] (.42,.79)--(14.83,.79);
\node at (7.62,.39) {$(y_i-y_j)^2\,s_\Pa([\mathrm{pt}])=(x_i-x_j)^2[\mathrm{pt}]$ \quad in shifted equivariant homology.};
\end{tikzpicture}
\caption{The real slice of $Y(Y-z^2+t)=0$ for $t=0$ and $t>0$. At a node the allowed values lie in a line in $\C_i\oplus\C_j$. Choosing $e_j$ forces a zero on branch $i$. The two choices differ by $x_i-x_j$ after specialization.}\label{fig}
\end{figure}

At a node there is a projective line of choices for matching the two values. Figure~\ref{fig} explains the factors of the map. The issue is to show that moving the intersections off the old singularity preserves all the relevant homology. We do this on the compactified Jacobian, testing every character of a covering group. Testing all characters detects even modules supported on a proper closed subset with no finite-order points.

Laumon identified the covering and formulated the comparison with a partial normalization \cite[\S1.4]{L}, treating the unitary problem under purity in \cite{L2}. Chen studies deformations and decompositions of finite abelian covers and the passage to the affine Springer fibre \cite[\S\S4--5]{Ch}. The argument below uses a correspondence over the locus where differently marked branches separate. It works directly with arbitrary complex rank-one systems, gives a specialization map over the group ring and identifies its effect on torus-fixed classes. Our results concern complex homology. The arithmetic fundamental lemma and the Weyl group actions in \cite{GKM} are separate questions.

\section{A family of compactified Jacobians}\label{family}
Work at one singular point. Distinct points give products throughout. We can use polynomial parametrizations on the normalization. In fact truncate the coordinates $Y_i(u_i)$ so far that the change belongs to $zO$, using the conductor of $O$ in $\widetilde O$. The new powers $1,Y,\ldots,Y^{n-1}$ still form a basis by reduction modulo $z$ and Nakayama's lemma. The order in its normalization, all its projections, the lattice spaces and the actions have stayed fixed. Taking the product over the conjugates of each parametrization gives polynomial factors over $\C[z]$. Write $g=\dim_\C(\widetilde O/O)$.

\subsection*{The curve and its covering}
Choose distinct points $p_i$ on $\PP^1$ and coordinates $u_i$ there, given by fractional linear functions. Replace the discs about the $p_i$ by the plane germ, gluing along the annuli above a small boundary circle in $z$. Denote the integral rational curve by $C_0$ and its degree-zero compactified Jacobian by $\J_0$. Fix a smooth exterior point $q$. We rigidify sheaves there. Our degree convention on lattices is
\[
 \iota_O(L)=\dim O/(O\cap L)-\dim L/(O\cap L).
\]
Gluing $L$ to the trivial sheaf outside gives degree $-\iota_O(L)$. On $X_\Pa$ we use the sum of the indices relative to the $O_B$. A superscript $0$ will mean total index zero.

Put $\Gamma=\Z^r$ and $\Gamma_0=\ker(\sum:\Gamma\to\Z)$. For $m\in\Gamma_0$ let $r_m$ have divisor $\sum m_i p_i$ on $\PP^1$ and value one at $q$. Multiplication by $r_m$ defines the deck action in
\begin{equation}\label{cov}
 X^0\longrightarrow X^0/\Gamma_0=\J_0.
\end{equation}
We recall the topological argument of \cite{L}. Every sheaf is trivial on the punctured normalization $\PP^1\setminus\{p_i\}$. Algebraic frames there differ, after rigidifying, by precisely these functions. Gluing on finite jet spaces is continuous and gives the displayed bijection on the quotient. If the projections of a lattice have orders $l_i$ and the conductor contains $\bigoplus u_i^{c_i}\C[[u_i]]$, the lattice contains $\bigoplus u_i^{l_i+c_i}\C[[u_i]]$. Thus $\sum l_i$ is bounded at fixed index, and a compact set of bounded lattices meets every orbit. The action is free and properly discontinuous. Indeed, locally one can bound the projection orders above by requiring a nonzero projection to jets below given bounds. The bound on their sum then bounds them below. Only finitely many translates can meet such a bounded neighbourhood. This proves the covering assertion and the homeomorphism by compactness. The same proof works for several singularities on the same rational normalization. As operators on homology $r_m$ and $x^m$ agree, since their ratio is a tuple of units, connected to one even on finite jets. This also holds equivariantly.

\subsection*{Deformation and characters}
Vary the coefficients of $F$ of $Y$-degree below $n$ by polynomials in $z$ of sufficiently high bounded degree, in a small ball $B$ of dimension $b$. Glue to the same exterior. On the boundary annuli the sheets continue uniquely from the original covering and give holomorphic identifications over $z$. This gives a proper flat analytic family $C\to B$. The exterior is connected and every interior component meets it, since the projection to the disc is finite and no component is compact in the interior. The curves are integral, since they are reduced on the annuli and are hypersurfaces. A positive multiple of the exterior section $q$ gives a relative projective embedding after shrinking $B$.

Write $f:\J\to B$ for the relative compactified Jacobian and $P=\Pic^0(C/B)$ for the open relative group of line bundles. We use the following facts for a locally versal family of integral locally planar curves.
\begin{itemize}
\item The compactified Jacobian has smooth total space of dimension $b+g$, with integral projective fibres of dimension $g$ and dense open line bundle locus.
\item The locus where the genus of the normalization is at most $g-\delta$ has codimension at least $\delta$.
\end{itemize}
For the first fact see \cite[Appendices A, B]{Fg} and the Abel map for large degree from the Hilbert scheme of points \cite[Theorem 3]{MS}. For the second see \cite[Theorem 4]{MS}. The tangent test for local versality holds since polynomial jets span the Tjurina algebra. The restriction to degree below $n$ in $Y$ suffices by division by $F$. Versality persists after shrinking. The relative constructions can equally be made by pullback from an embedded Hilbert family, using a high multiple of $q$.

A complex character of $\Gamma_0$ has the form $m\mapsto\prod\chi_i^{m_i}$, with $\chi_i\in\C^\times$ determined up to a common multiplier. Let $\LL_\chi$ denote its local system on $\J_0$ from \eqref{cov}, extended over $\J$ near the central fibre. In detail, a compact analytic fibre has arbitrarily small neighbourhoods retracting onto it by triangulation, and by properness the inverse images of neighbourhoods of zero are cofinal. Thus coverings, their identifications and local systems extend as germs. We use the same argument below for other proper families. Choose the convention for associated lines so the following transition scalars are $\chi_i$. The opposite convention replaces all the characters by their inverses.

\begin{lemma}\label{abel}
Pull $\LL_\chi$ back by the Abel map $p\mapsto\m_p(q)$ on $C$. On the exterior and on the whole interior the resulting system is trivial. The gluing scalars on their common annuli are the $\chi_i$ up to one common multiplier.
\end{lemma}
\begin{proof}
On the central curve choose on the normalization the rational function of divisor $p-q$ for a moving smooth $p$. It identifies the moving ideal, twisted by $q$, with the trivial frame outside the modification. For $p$ near $p_i$, divide the local ideal of the moving point by this function. This gives a lift across $p_i$ to the bounded lattice space, with limiting lattice $f_i^{-1}\m_0$ for $\operatorname{div}(f_i)=p_i-q$, where $\m_0$ is the ideal of the singular point. To see continuity, on the discs the only moving denominator has a simple zero at the moving point, cancelled by the ideal. At the origin a fixed power of the conductor bounds the resulting lattices on both sides. The family is flat by the ideal sequence of the moving section, or by taking the quotient by a common lower bound. Two lifts over the singular point differ by the divisor $p_i-p_j$, with the sign set by the choice of transitions. The interior contracts on the central curve, while the exterior has the rational frame. Use slightly overlapping closed pieces with boundary in the annuli. The same trivializations extend as germs by compactness and triangulation, and the transition constants persist on each connected annulus.
\end{proof}

\subsection*{The factorization locus}
Let $\Pc$ group equal values of $\chi_i$. Call these values colours. Write $a$ for the sum of the intersection numbers between different colours, reserving $h$ for the original partition $\Pa$. For each colour $D$ write $F_D$ for the product of its branch equations. Let $U\subset B$ denote the germ where $F_b$ factors on the disc with the boundary sheets prescribed by the colours. Replacing the interior by the disjoint union of these factors gives a finite partial normalization $\nu:C'\to C|_U$. The exterior is unchanged. Put $f':\J'\to U$ for its relative compactified Jacobian and $i:U\to B$ for the inclusion.
\begin{lemma}\label{locus}
The germ $U$ is smooth of codimension $a$. The family $C'$ is locally versal, of arithmetic genus $g-a$. On a dense open subset of $U$ the curve $C'$ is smooth and $C$ has just $a$ ordinary nodes. A parameter belongs to $U$ if and only if each connected component of the normalized interior meets boundary circles of only one colour.
\end{lemma}
\begin{proof}
Use the Banach algebra of holomorphic functions in the disc continuous on its closure. For multiplication of the monic factors the derivative on variations of lower $Y$-degree is
\[
 (V_D)_D\longmapsto\sum_D V_D\prod_{E\ne D}F_E .
\]
This square matrix over the disc algebra has determinant the product of the pair resultants up to sign, as seen by evaluation at distinct roots and continuation. Its order at zero is $a$, and it is invertible away from zero after choosing the disc. The range is closed of codimension $a$. Indeed the adjugate gives a bounded inverse on the range by the boundary maximum principle, and the conditions for removability are finite jet conditions of total number $a$ by Smith form at zero. The kernel vanishes. Add an $a$-dimensional complement and apply the inverse function theorem. Polynomial variations surject to the complement, so the finite-dimensional slice is transverse. For arbitrary prescribed deformation jets on the factors take polynomial $V_D$ realizing them. Their displayed image lies in the chosen slice for a sufficiently large degree bound. This proves local versality of the factors and smoothness of $U$.

A component of the normalized interior meeting only one colour contributes all its sheets to that colour. Their symmetric functions extend across critical values by boundedness. This gives the required monic factors, close to the originals by the boundary maximum principle. The converse follows by normalization. The length of the partial normalization is $a$ by conservation of the resultant orders, which gives the genus. Finally one can perturb the polynomial factors independently within a fixed finite degree bound before multiplying. Free values and first derivatives make the factors smooth and their intersections transverse with no triple points, by the incidence dimension count on the disc. We may enlarge the original degree bound to include these products. Openness and the smooth germ just proved give density.
\end{proof}

\begin{thm}\label{b}
For every complex character there is an isomorphism over the germ $B$
\begin{equation}\label{tw}
 \K_\chi=Rf_*\LL_\chi \ \simeq\ A=i_*Rf'_*\C[-2a].
\end{equation}
On the locus of $a$ nodes it is pullback to the space of gluing lines followed by integration over $(\PP^1)^a$.
\end{thm}

All complexes in \eqref{tw} are Betti complexes. In particular, the assertion includes the specialization maps on both sides. For a parameter in $U$ the twist on the right has disappeared even if the character has infinite image.

\section{From nodes to arbitrary singularities}\label{proofB}
We first locate the support. Write $P_v=\Pic^0 C_v$ at a parameter $v$. For a line $L$ on $\J_v$ understood as a rank-one local system, the action map $m$ satisfies
\begin{equation}\label{coact}
 m^*L\simeq (L|_{P_v})\boxtimes L
\end{equation}
after fixing a frame at the identity. This follows by restricting to the two factors, since the fundamental group of a product is the product.

\begin{lemma}\label{support}
The complex $\K_\chi$ is supported on $U$, and $\LL_\chi$ is trivial on $P|_U$.
\end{lemma}
\begin{proof}
Off $U$ join boundaries of different colours through the smooth part of a normalized interior component, avoiding the finitely many exceptional points. Return through the exterior. By Lemma~\ref{abel} the resulting Abel loop in $P_v$ has nontrivial monodromy. Pull back \eqref{coact} along that loop times $\J_v$. The cohomology of a circle in this local system vanishes. Restriction at the identity is the identity on cohomology, forcing the latter to vanish.

On $U$ every smooth Abel loop has trivial monodromy, since an interior passage joins boundaries of the same colour. This suffices for $P_v$. For $d$ large, the Abel map from the $d$th symmetric power of the smooth locus onto $P_v$, with the appropriate translation and inversion, has local sections and path-connected fibres. Indeed the complete linear systems form a projective bundle and we delete the hyperplanes of sections vanishing at singular points. Thus the map surjects on fundamental groups. The system on the symmetric power is trivial by \eqref{coact} and the smooth Abel calculation. Equivalently one can lift a loop to paths of $d$ points and concatenate according to their final permutation.

Trivialize at the identity section over the contractible germ $U$ and transport inside each fibre. This is continuous, since any path in a smooth group fibre extends locally over the base by finitely many submersion charts. The same argument trivializes $m^*\LL_\chi\otimes\pr_2^*\LL_\chi^{-1}$ on $P|_U\times_U\J|_U$ using the identity section and the smooth projection onto $\J|_U$. This trivialization respects multiplication by uniqueness.
\end{proof}

\subsection*{Integration at a node}
Let $\widehat C$ be an integral curve, $\widehat C'$ its partial normalization at a node, and $p_1,p_2$ the preimages. Denote their compactified Jacobians by $J,J'$. A rank-one torsion-free sheaf $G$ on $\widehat C'$ is locally free at the two points. Let $b:V\to J'$ be the bundle of lines in $G_{p_1}\oplus G_{p_2}$. Requiring the values of a section to lie in the chosen line defines $p:V\to J$. The two axis sections map to the nonfree locus by $G\mapsto\nu_*G(-p_j)$, where $j$ indexes the omitted value. This locus is a copy of the degree $-1$ compactified Jacobian of $\widehat C'$. The map is an isomorphism off the axes and has two points over each nonfree sheaf. These statements follow by the local description of the node as pairs of series with common constant. After scaling its two projections to the unit ideals, a module contains the conductor, and its space of constants is either the graph of an isomorphism or the whole plane.

\begin{lemma}\label{nodes}
Let $L$ be a rank-one system on $J$, and let $p^*L=b^*L'$ using the simply connected fibres. Suppose that the Abel map on $\widehat C$ has nontrivial monodromy along a loop through the node returning on a smooth path between the preimages. Then
\[
 b_!p^*: H^k(J,L)\longrightarrow H^{k-2}(J',L')
\]
is an isomorphism. Here $b_!$ integrates over the projective line. For several nodes with this property, integration over their product has the same conclusion.
\end{lemma}
\begin{proof}
Since $p$ is proper with finite fibres, $Rp_*=p_*$ on these sheaves. There is a short exact sequence
\[
 0\longrightarrow L\longrightarrow p_*p^*L
 \xrightarrow{\ \mathrm{difference}\ } L|_{\mathrm{nonfree}}\longrightarrow0
\]
with the last term extended by zero. On the summand $b^*H^*(J',L')$ the two restrictions in the difference are isomorphisms induced by translations. Their ratio is scalar on cohomology. Indeed the change of base is tensoring by $\OO(p_1-p_2)$ or its inverse. Move one point to the other along the given path to obtain a homotopy with coefficient transport. The remaining identification differs by a scalar since $J'$ is connected. To evaluate it take the sheaves $\m_p(q)$ as $p$ travels along the path. Their lifts have bases $\OO(q-p)$ and end on opposite axes over the same sheaf $\m_{\mathrm{node}}(q)$. In a local parameter a zero tending to the node forces the corresponding value to vanish, which gives these endpoints. Consequently the scalar is the specified Abel monodromy or its inverse. The difference is invertible on the base summand.

The long exact sequence now identifies $H^k(J,L)$ with the kernel of the difference in $H^k(V,b^*L')$. Fibre integration is an isomorphism on this kernel by the projective bundle formula. For another node the chosen Abel loop can avoid the first one. On such a loop pullback to the new base agrees with the Abel system there, since the sheaves are free at the first node. This proves the iterated assertion.
\end{proof}

\subsection*{The correspondence over the factorization locus}
Inside $\J|_U\times_U\J'$ take the closure $Z$ of the graph $G\mapsto\nu^*G$ on line bundles. This is a proper analytic correspondence. For instance take the proper incidence of nonzero homomorphisms $G\to\nu_*G'$ modulo scalars and retain the closure of its line bundle locus. In local projective charts the homomorphisms are the kernel of a matrix, obtained from a presentation by sufficiently negative twists and cohomology and base change. Any such map is injective and has quotient of length $a$ by Euler characteristic. Over invertible $G$ its adjoint is an isomorphism by equality of degrees. Thus the graph is the component dominating the line bundle locus. The same description by lines as above identifies the incidence there and over the open family of $a$ nodes with the gluing model over $\J'$. At the nodes, the proper map of the gluing model to the graph has degree one, which suffices for its fundamental class.

The dimension of $Z$ is $b+g-a$ and that of $\J'$ is $b+g-2a$. The trivialization of Lemma~\ref{support} makes its top fundamental class a class with coefficients in the pullback of $\LL_\chi^\vee$. Indeed on an irreducible space such a top Borel--Moore class extends uniquely from a dense smooth open by the dimension bound on the complement. It gives
\begin{equation}\label{psi}
 \psi_\chi:\ \K_\chi\longrightarrow A.
\end{equation}
More explicitly restrict first to $U$, resolve the graph, pull back, trivialize and take the proper trace to the smooth total space $\J'$. The line system on the resolution is trivial because its smooth dense open surjects on the fundamental group of the resolution. The trace has shift $-2a$ by the two dimensions. The construction depends only on the fundamental class. In sheaf terms, for projections $p_1,p_2$ from the graph the class is a map
\[
 p_1^*\LL_\chi\longrightarrow p_2^!\C[-2a],
 \qquad p_2^!\C[-2a]=\omega_Z[-2\dim_\C Z],
\]
where $\omega_Z$ is the dualizing complex. Adjunction gives \eqref{psi}. This description also proves compatibility with smooth base change.

On the dense nodal open of $U$, Lemma~\ref{abel} gives the required monodromy at each node. For the return path go out along the corresponding sheets and use the common exterior. The pullback system on the bundle of gluing lines is trivial since it is trivial on the open line bundle locus and the total space there extends to a smooth bundle over the Jacobian of a smooth curve. Lemma~\ref{nodes} proves that $\psi_\chi$ is an isomorphism on this open.

We record which equivariance is needed at the special parameters. The group $P|_U$ acts on the graph through tensor product on the first factor and tensor product by the pulled back line on the second. Pull the correspondence back over $P|_U$ and compare its translate with itself. The transformation of the two families over this base is an isomorphism preserving the graph, and the twisted classes agree on the dense line bundle locus by the multiplicative trivialization in Lemma~\ref{support}. Hence they agree everywhere by uniqueness of the top class. After proper base change to $v\in U$ the induced map commutes with the cohomology operations of $H_*(P_v)$, obtained by pulling back by the action and taking slant products. In fact the equality over $P|_U$ restricts to the equality of pullbacks over $P_v$, including all positive-degree K\"unneth components. This argument uses smooth base change over the group before passing to a point. It makes no smoothness assumption on the special graph fibre.

The same compatibility holds for the Verdier dual of the map. Both complexes are supported on $U$, so we may dualize on $U$. Duality commutes with pullback to the smooth group over $U$ up to the common shift by twice its relative dimension, and carries the action isomorphism to the one for the dual system. For clarity, on the original base the action on the dual can also be read by pulling back to $P\to B$. There the coefficient factor is the dual of $\LL_\chi|_P$, rigidified at the identity. The relative form of \eqref{coact} follows by trivializing the ratio along the connected group fibres as in Lemma~\ref{support}. The action transformation is an isomorphism, so relative duality gives the asserted identification, with the coefficient factor trivialized on $U$.

\subsection*{Why no additional summand can occur}
The following dimension argument uses the abelian part of the generalized Jacobian, as in the support theorem of Ng\^o \cite{N}. We include it to handle the coefficient systems in \eqref{tw}.

\begin{lemma}\label{exterior}
At $v\in U$ let the genus of the normalization be $l$. On the cohomology of both sides of \eqref{psi} there are common exterior algebra operators of degree $-1$ on $2l$ generators. Both graded modules are free over this exterior algebra. The maps above commute with its action.
\end{lemma}
\begin{proof}
The map from $P_v$ to the Jacobian $D$ of the normalization is surjective with connected kernel, the quotient of the local unit groups. Lift a basis of $H_1(D)$ to $H_1(P_v)$. Its action gives operators $d_i$ satisfying the exterior relations by the group law and graded commutativity of the Pontryagin product.

We explain why the dual classes exist on the compactifications. The determinant of cohomology line of the universal sheaf, twisted by a fixed smooth divisor to Euler characteristic zero, has first Chern class $\theta$. On $P_v$ its class is up to sign the pullback of the principal polarization of $D$. Indeed the normalization sequence for a line bundle differs from the normalized bundle by finite jets at the preimages. Filter the finite quotient by its local composition series. Its determinant involves evaluations of the rigidified line bundle at points. These have zero first Chern class since all points can be joined to the rigidifying point. On the normalization the determinant is the usual theta class up to such evaluations. The same computation applies on the second compactification since its normalization is the same.

Slant the action pullback of $\theta$ by the lifted cycles. On the group these degree-one classes pair with the cycles by the nondegenerate alternating polarization form. Taking linear combinations gives classes $v_j$ with dual pairings. Cup product $c_j$ by $v_j$ acts also on twisted cohomology. The action pullback of $v_j$ is its sum on the two factors, by restriction in degree one. Hence
\[
 d_i c_j+c_jd_i=\delta_{ij}.
\]
Together with the exterior relations for the $c_j$ these identities give freeness. For one pair the module is the direct sum of $\ker c_j$ and $d_j\ker c_j$, with $c_j$ inverse on the second summand. Iterate on the kernel for the remaining pairs. Compatibility follows from the preceding correspondence argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{b}]\phantomsection\label{pb}
Let $m=b+g$. Proper duality and smoothness of the two total spaces give
\[
 \mathbb D_B\K_\chi=\K_{\chi^{-1}}[2m],
 \qquad \mathbb D_B A=A[2m].
\]
Dualize $\psi_{\chi^{-1}}$ and shift back to obtain $\phi:A\to\K_\chi$. Then $u=\psi_\chi\phi$ is an endomorphism of $A$ invertible on the dense nodal open. It is invertible on $\mathcal H^{2g}A$ everywhere on $U$. Indeed that sheaf is constant of rank one there, as the top power of a relative ample class generates it on every integral fibre.

Suppose $u$ fails to be invertible. Take a general point $v$ of a maximal stratum of its failure set, of codimension $c$ in $B$. Shrink about $v$ so this set is a closed smooth stratum with inclusion $j$, and the restrictions and corestrictions are locally constant in cohomology. In the triangle from $j^!A$ to $j^*A$ the third term sees only the complement and $u$ is invertible there. The generalized zero eigenspaces on the first two terms therefore agree degree by degree. This follows from the long exact sequence, since generalized eigenspaces are exact on finite-dimensional vector spaces with endomorphism. The stalk has degrees at most $2g$, with no zero eigenvalue in degree $2g$. Duality on the stratum bounds the costalk along it below by
\[
 2m-2(b-c)-2g=2c.
\]
Thus the nonzero generalized zero eigenspace has to fit in $[2c,2g-1]$. It is a direct summand over the exterior algebra of Lemma~\ref{exterior}, hence free since that algebra is local. If $\delta=g-l$, the cogenus bound gives $c\ge\delta$. We obtain
\begin{equation}\label{short}
 2l\ \le\ (2g-1)-2c\ \le\ 2l-1,
\end{equation}
a contradiction. This proves invertibility.

Consequently $\phi u^{-1}$ splits $\psi_\chi$. Write $\K_\chi=A\oplus E$ using this section. If $E$ is nonzero, again take a general smooth stratum of its support. There $j^!E=j^*E$ locally. The dual of $E$ is a summand of $\K_{\chi^{-1}}[2m]$, giving the same lower bound. The upper bound is $2g-1$ because $A$ accounts for the entire top degree. Indeed the top cohomology with rank-one coefficients has dimension at most one by removing the complement of the connected smooth dense open and using compact supports. The stalk cohomology of $E$ is the kernel of the split surjection on cohomology, hence free over the exterior algebra. This gives \eqref{short} again and proves \eqref{tw}.
\end{proof}

\section{Specialization on the covering}\label{cover}
Fix $\Pa$ again. Move the factor $F_B(z,Y)$ for a block $B$ to $F_B(z,Y-\lambda_B t)$ with generic different constants $\lambda_B$. Include this arc in the previous versal slice by taking the degree bound large enough. The old singularities within each block move unchanged. For all sufficiently small nonzero $t$ the different blocks meet at $h$ ordinary nodes away from $z=0$. Indeed on the normalization of the fibre product of two branch discs over $z$ the difference of their $Y$ coordinates is a nonconstant function vanishing at zero whenever they meet there. A nearby nonzero level has simple preimages away from zero. Generic ratios of the displacements avoid triple coincidences of different blocks by the dimension of the image of a curve in the space of two differences. Within a block different sheets are disjoint away from zero in the punctured disc. The resultant counts the nodes. We use a finite base change to label their preimages. These points are algebraic functions of the arc parameter.

Write $J_t$ for the compactified Jacobian along this arc. Normalizing its $h$ new curve nodes gives the constant rational curve with the block singularities at the marked groups of points. Denote its compactified Jacobian by $J_\Pa$. It has the cover $X_\Pa^0$ of \eqref{cov}, allowing every distribution of indices with total zero.

\begin{lemma}\label{spec}
Suppose $\chi_i\ne\chi_j$ across every pair of blocks. Specialization in cohomology
\[
 H^*(J_0,\LL_\chi)\longrightarrow H^*(J_t,\LL_\chi)
\]
is an isomorphism for small $t\ne0$. Integration on the bundle of gluing lines then identifies the target with $H^{*-2h}(J_\Pa,L')$, with $L'$ induced by pullback to the bundle.
\end{lemma}
\begin{proof}
The partition by colours refines $\Pa$. The whole arc lies in $U$. On it the family $C'$ of Theorem~\ref{b} is constant. Within each colour every branch has undergone the same translation in $Y$, and the exterior and its identifications in the $u_i$ coordinates are unchanged. Thus the restriction of \eqref{tw} is constant, giving the first isomorphism. Lemmas~\ref{abel} and \ref{nodes} give the second, by returning from each new node through the exterior. In particular no assumption of constant coefficients on $J_\Pa$ enters this step.
\end{proof}

It suffices to treat a single singularity in proving Theorem~\ref{a}. At different points take products of the maps for the induced partitions. We will invert just $Q$. For a single point every pair of branches has positive intersection number, so a character with $Q\ne0$ has different values across blocks.

\subsection*{The lifts of the gluing lines}
Let $D_t$ be a small parameter disc about zero (including the base change) and extend the covering \eqref{cov} to a $\Gamma_0$-cover $\widetilde J$ of the family over $D_t$. We use homology of this family as a germ at $0$, identified with that of $X^0$. More explicitly one can take a small closed tube retracting up to homotopy onto the central fibre. For the proper map to the disc, triangulate the subanalytic function $|t|^2$ on a compact tube. Below its first positive vertex value the sublevel set retracts to its zero set. This works also for the lifted cover. The torus acts throughout by changing the gluing frames on the boundary annuli by constants. It acts on the cover by lifting the action from the identity. In fact the action of the universal covering group lifts by homotopy lifting, and loops act trivially, as can be checked over the central fibre on every component. Inclusion of that fibre is an equivariant map and a homotopy equivalence on underlying spaces, hence induces isomorphisms on the finite Borel constructions.

At a fixed small $t\ne0$, on the covering of $J_\Pa$ the values at all the new points have their exterior rational frames. The gluing map is
\begin{equation}\label{glue}
 X_\Pa^0\times(\PP^1)^h\longrightarrow J_t.
\end{equation}
Here the frames are taken on the punctured normalization, extended from the exterior. The deck action is diagonal. Besides multiplying the lattice by $r_m$, it scales each pair of values by $r_m$ at the two preimages. The quotient of the source is precisely the bundle $V_t$ of gluing lines over $J_\Pa$. The action of $T$ on each line is that of the corresponding two coordinates. The following step specifies which lift of \eqref{glue} to use, including its value at the axes of Figure~\ref{fig}.

\begin{lemma}\label{lift}
The map \eqref{glue} lifts $T$- and $\Gamma_0$-equivariantly to $\widetilde J$. At a coordinate lattice and a choice of axes its limit in the central covering is the same lattice with one extra zero at each omitted branch value, counted with multiplicity.
\end{lemma}
\begin{proof}
Keep the exterior frame before dividing out by rational functions. On branch $i$ use the polynomial
\[
 D_i(t,u_i)=u_i\prod_{e\ {\rm on}\ i}(u_i-p_{ie}(t)),
\]
where $p_{ie}(t)$ is the coordinate of the new point over node $e$. These points all tend to zero. For a positive integer $N$ consider modifications on the normalization between the lower bounds $D_i^N$ and the upper bounds $D_i^{-N}$, imposing stability under $z,Y$ and total index zero relative to the curve. Write $W_N$ for this space over the disc. It is proper. Indeed the quotient of the bounds is the direct sum of the finite free jet spaces modulo $D_i^{2N}$, after clearing denominators. Stability under the two multiplication matrices is closed in the Grassmannian, and the required dimension is constant since the colength of the curve in its normalization is $g$. These are all the local module conditions, by polynomial approximation on a finite scheme. Gluing the modification to the exterior gives a map to the family of compactified Jacobians. The central space is a bounded stage in $X^0$.

Pull the cover back to $W_N$. On its entire central fibre there is a specified section, the lattice itself. This section extends uniquely as a germ near that fibre by triangulation and properness. The extensions for different bounds agree as germs on the smaller bounds. A bounded stage of the source of \eqref{glue}, for all small nonzero $t$, maps into one such $W_N$. Indeed the old bounds are fixed at zero and each new node requires only the condition on values. The map varies continuously on the punctured disc by the Chinese remainder decomposition of the jets. Thus we have a lift for small $t$ on each stage. Continue it to a common nonzero $t$ along a fixed ray by path lifting. Agreement near zero implies agreement on overlaps everywhere along that ray.

Multiplication by $r_m$ maps any one bound into a larger one continuously over the disc. Its only zeros and poles there lie at the marked centres. The prescribed sections intertwine this map and the deck transformation on the central fibre, so they do so as germs, hence on the lifted source. The same argument works for the torus, or one can use connectedness and uniqueness of lifts. At a coordinate lattice with an axis at every node the modification on a branch of order $k_i$ is generated by
\[
 u_i^{k_i}\prod_{e\ {\rm omitting}\ i}(u_i-p_{ie}(t)).
\]
This family extends in $W_N$ to the claimed coordinate lattice. The choice of the central sections proves the assertion on the cover.
\end{proof}

Compactness matters here. A choice of arbitrary lines need not have a unique limiting lattice as those lines vary. A section on the whole bounded central space determines all the needed lifts at once.

\subsection*{The group ring map}
Take the homology transfer of the oriented $(\PP^1)^h$-bundle over $J_\Pa$, lifted to its cover, then the proper-on-stages gluing map of Lemma~\ref{lift} into the tube and the inverse to inclusion of the central space. The first operation on the covering is the external product with the fundamental class. The index is preserved, since passing from $O$ to the block order adds length $h$ and the $h$ nodal conditions remove it. This defines $s_\Pa$ on index zero. Extend to all indices by the same translation $x_1$ on both sides. The agreement of $r_m$ with $x^m$ on homology gives $\Lambda$-linearity.

\begin{proof}[Proof of the localized isomorphism in Theorem~\ref{a}]\phantomsection\label{pa}
Set $\Lambda_0=\C[\Gamma_0]$. The map on index zero is induced in the derived category of $\Lambda_0$-modules between perfect complexes of chains with the shift by $2h$. To see this, the covering chains are represented by lifts of finite cellular complexes on the compact bases. For the transfer one can embed the bundle fibrewise over the compact base into a trivial Euclidean bundle, take the tubular collapse and use the oriented Thom isomorphism. These constructions pull back to the covers. Their chain maps and quasi-isomorphisms commute with change to any rank-one coefficients, as follows also by using the relative Thom class on the base and lifting a cellular model. The gluing lift is equivariant and the final inverse is the inverse of a lifted homotopy equivalence. Thus derived tensor with a residue character gives the homology transfer and specialization for the corresponding local systems on the quotients. In particular the system $L'$ in Lemma~\ref{spec} is precisely the system from $X_\Pa^0$ since the pullback cover on $V_t$ is the pullback of that cover by Lemma~\ref{lift}. This remains true for a disconnected source cover.

Dualizing at a character gives the maps of Lemma~\ref{spec}, with inverse character if needed. The cone is therefore acyclic over every residue field with
\[
 Q_0=\prod_{i\mid j}(1-x_i/x_j)^{d_{ij}}\ne0 .
\]
A perfect complex over $\Lambda_0[1/Q_0]$ with zero derived fibres at all closed points vanishes, by localization at maximal ideals and Nakayama's lemma. Extension in the index direction gives the ordinary assertion since $Q$ and $Q_0$ differ by a unit. The same conclusion holds for the finite Borel constructions by comparison of their homology spectral sequences over $(\PP^N)^r$. Fibre integration, gluing and inclusion commute with base change. This gives both stabilizations, using the uniform fibre dimension bound for the shifted version. Such a bound follows from the conductor bounds in \eqref{cov}, or the dimension of $\J_0$.

We check the weights separately, since the character used in the comparison can have infinite order. Take a projective bounded source stage $D$, including the factors of gluing lines. On a punctured algebraic base curve with the marked points labelled, the modification $D\to W_{N,t}$ is algebraic. Indeed the matrices on the finite jets are polynomial or regular after separating the marked points, and the imposed lines are tautological. Take the closure of the graph over the base in $D\times W_N$, locally at the chosen point of the base curve. This is a proper algebraic family with general part the product with $D$. The map in cohomology from $W_{N,0}$ to $D$ is pullback to the central graph followed by specialization to this product. It is the dual of our map before the external product. Both maps are restriction from a sufficiently small tube, by the central section used in Lemma~\ref{lift}. 

For precision, specialization here is a morphism of mixed Hodge structures even for singular $D$. Apply the natural map from restriction at the origin to nearby cycles to the proper direct image of the constant complex of the graph. Proper base change identifies the source and the constant family gives $H^*(D)$ with its usual mixed Hodge structure as target. These are the specialization and direct image functors of mixed Hodge modules \cite{Sa,Sch}. Equivalently on the underlying complexes this is restriction to a nearby fibre along the chosen ray. The entire graph construction also works on each finite mixed space by association to the algebraic torus bundle. The fundamental class of the product of projective lines contributes the twist $(h)$. Taking direct limits proves the assertion. Strictness persists after localization, which is the filtered limit of multiplications by elements of degree and weight zero.
\end{proof}

\subsection*{Refinement and injection}
The geometry of the map gives more than invariance of the localized answer. In the next lemma one can also use any subtorus of $T$.

\begin{lemma}\label{composition}
The maps $s_\Pa$ are injective before inversion. If $\mathcal R$ refines $\Pa$, then
\begin{equation}\label{trans}
 s_{\mathcal R}=s_\Pa\circ
 \bigotimes_{B\in\Pa}s^{B}_{\mathcal R|B},
\end{equation}
where the inner map is the product construction on the block spaces. At a torus acting across several blocks this means the map on the common mixed space.
\end{lemma}
\begin{proof}
The source is extended by the independent Laurent variables for the indices of the blocks. On it every $x_i-x_j$ across blocks is regular. In fact writing $x_i$ as a reference translation on its block times an internal degree-zero translation makes this a unit times a monic linear polynomial in one index variable with invertible constant coefficient. The isomorphism after localization proved above now gives injectivity. The same localization proof over finite Borel bases works for any subtorus.

We give the specialization details for \eqref{trans}. They also remove the choice of generic slopes. On a bounded source stage one may compute $s_\Pa$ entirely on the framed modification spaces $W_N$. Send the product of the stage and the projective lines to a nearby bounded space and use the inverse to central inclusion on homology in a small tube. This agrees with the lifted construction by the section of Lemma~\ref{lift}. It works in every index because multiplying a branch by $u_i$ increases the bound, acts by the indicated translation at zero and rescales the two values at each of the new points by nonzero constants at a nearby parameter. These rescalings preserve the transfer. Thus the same bounded model in all indices gives the extension already used in Theorem~\ref{a}.

Allow independent small displacements of the factors. The spaces $W_N$ still exist over a ball of displacements. To form $D_i$ without labelling the new points, use the Weierstrass factors on the $i$th disc of the equations of the other blocks evaluated on its displaced parametrization. They specialize to powers of $u_i$. In particular the bounds work uniformly through collisions. Choose a tube retracting up to homotopy to its central fibre, by triangulating the squared norm on the ball as above. In a sufficiently small ball the open set of displacements with simple new nodes is path connected, being the complement of a proper analytic subset. Along a path the maps from the bounded stage times the gluing lines are homotopic in this tube, up to relabelling those lines. Such permutations preserve the fundamental class. The same reasoning works on finite mixed spaces. All uses of small tubes here can be made after fixing the bounded source and a finite base.

Displace a fine factor $D\subset B$ by $v_B+w_D$. First choose generic $v$ small, then generic $w$ much smaller. For fixed $v$ the intersections between different coarse blocks stay in disjoint discs away from the old centres, with one point on each participating branch there. The remaining modifications take place on the central discs for the individual coarse blocks. On a neighbourhood of $w=0$ we therefore have a continuous map from the product of the inner bounded modification families and the outer gluing lines to the full bounded family over $v+w$. Indeed, at the disjoint outer points impose the value conditions and on the central discs keep the inner modifications. The direct sum of these jet conditions varies continuously by the Chinese remainder theorem, even over $w=0$. One may increase the full bound once to contain the inner bounds and the simple outer modifications. The inner bounds depend only on the original stage and the numbers of intersections, so this increase can be chosen before shrinking $v$.

For $w\ne0$ generic this is the single gluing construction for $\mathcal R$. At $w=0$ its restriction to the central inner stages is the gluing construction for $\Pa$ at $v$. Inside the full tube, applying the map on a nearby inner fibre equals first specializing to the central inner stages and then applying its restriction there. This is naturality of the inverse to central inclusion on the small inner tubes. The transfers on the product of the projective lines compose by their complex orientations. Specializing the outer family gives \eqref{trans} on the chosen stage. Enlarging bounds and passing to the limit proves the lemma.
\end{proof}

\section{The transfer before localization}\label{transfer}
Let $j:X_\Pa\hookrightarrow X$ be the direct sum inclusion, and denote its pushforward also by $j$. It decreases the relative index by $h$. In this section $M$ and $M_\Pa$ denote shifted $T$-equivariant Borel--Moore homology.
\begin{thm}\label{t}
For arbitrary branches, on all classes in either equivariant convention one has
\begin{equation}\label{line}
 s_\Pa\Delta=jQ .
\end{equation}
In shifted equivariant Borel--Moore homology there is a unique $\Lambda\otimes S$-linear map of degree $-2h$
\[
 \Psi_\Pa:M\longrightarrow M_\Pa,\qquad
 \Psi_\Pa j=\Delta,\qquad \Psi_\Pa s_\Pa=Q.
\]
It is defined before inversion, is an isomorphism after inverting $Q$, and composes under refinement of partitions. In $M$ one has
\begin{equation}\label{intersection}
 j(M_\Pa)\cap s_\Pa(M_\Pa)=j(QM_\Pa)=s_\Pa(\Delta M_\Pa).
\end{equation}
In ordinary homology one has $Qj=0$ when $h>0$.
\end{thm}
\begin{proof}\phantomsection\label{pt}
On the lines in $\C_i\oplus\C_j$ the divisors of the two coordinate projections have classes $y_i-c_1(\OO(-1))$ and $y_j-c_1(\OO(-1))$. Subtract to obtain
\[
 (y_i-y_j)\cap[\PP^1]=[e_j]-[e_i].
\]
This is a relative identity over every finite mixed base, valid on the transfer of any homology class by the Thom formula for the two sections. At the first endpoint the value on $i$ vanishes, and at the second the value on $j$ vanishes.

Here one must specialize the axes on a whole family of block lattices. Fix an axis at every new node and write
\[
 A_i(t,u_i)=\prod_{e\ {\rm omitting}\ i}(u_i-p_{ie}(t)),\qquad
 m_i=\deg_{u_i} A_i .
\]
For fixed $t\ne0$ first change the lattice at the old centres from $L$ to $A(t)L$ by componentwise multiplication. These multipliers are units at the old centres. Their action on every bounded stage is equivariantly homotopic to the identity through units. With this change the modification at the axes is multiplication by $A(t)$ on the entire union of discs, since at the new points we require precisely those simple zeros. It extends continuously in a common $W_N$ to multiplication by $(u_i^{m_i})_i$ at zero. Indeed apply multiplication by the monic polynomials to the sheaf extended from $L$ on the old discs. The image is flat, being isomorphic to the source, and the quotient in a common upper bound is flat by fibrewise injectivity. The central section in Lemma~\ref{lift} therefore gives the map $jx^m$ on homology. This argument avoids assuming that a general lattice is fixed by branch units. Multiplying the differences over all nodes gives \eqref{line}, with $\sum m_i=h$ accounting for the index. Forgetting the torus gives the ordinary assertion.

We now construct the reverse map. The fixed locus of the subtorus constant on the blocks is $X_\Pa$ by the weight decomposition. On any lattice its stabilizer in $T$ is the unit group of a unital subalgebra of $\C^r$, namely the constant diagonal endomorphisms preserving the lattice. Such a subalgebra consists of the functions constant on a partition. Hence torus localization on bounded stages makes $j$ invertible after inverting $\Delta$. For this argument work at one singular point, so all cross pairs have positive contact. At distinct points take products. 
On the other hand Theorem~\ref{a} makes $s_\Pa$ invertible after inverting $Q$. Thus there are two expressions for the reverse map
\begin{equation}\label{twoopens}
 Qs_\Pa^{-1}\quad\text{over }Q\ne0,\qquad
 \Delta j^{-1}\quad\text{over }\Delta\ne0 .
\end{equation}
They agree on the overlap by \eqref{line}.

The target allows these expressions to be joined without denominators. In each block choose a reference branch $b$. The scalar torus of the block acts trivially, and all index components are translates of index zero. Consequently $M_\Pa$ is extended from a module in the internal differences $y_i-y_b$ and ratios $x_i/x_b$ by the independent scalar variables $y_b$ and $x_b^{\pm1}$, one pair per block. Each cross factor of $Q$ is a unit times a monic linear polynomial in one of the Laurent variables, with unit constant coefficient. Each cross factor of $\Delta$ is monic up to sign in a polynomial variable. Thus $Q,\Delta$ are individually regular on $M_\Pa$, and $\Delta$ is regular modulo every power of $Q$. In particular
\[
 (M_\Pa)[1/Q]\cap (M_\Pa)[1/\Delta]=M_\Pa
 \quad\text{inside }(M_\Pa)[1/(Q\Delta)] .
\]
Indeed $\Delta^b u=Q^a v$ forces $u\in Q^a M_\Pa$. The assertion is immediate if $h=0$.

Apply this intersection to the two images of each class in \eqref{twoopens}. This gives $\Psi_\Pa$ with the stated identities, and uniqueness follows by inverting either factor. Composing under refinement gives the same map since the inclusions compose and their $\Delta$ factors multiply. Finally both $j$ and $s_\Pa$ are injective by regularity and localization. If $jv=s_\Pa u$ then $\Delta v=Qu$ by $\Psi_\Pa$. Regularity gives $u=\Delta w$ and $v=Qw$. This proves \eqref{intersection}.
\end{proof}

In particular the sum of the two images identifies under $\Psi_\Pa$ with $(Q,\Delta)M_\Pa$. The kernel of $\Psi_\Pa$ vanishes after either localization. These statements apply even if the individual blocks have equivariant torsion.

For split $\GL_n$ the fixed points of $T$ are coordinate lattices. Label them by their orders, using the same reference $\widetilde O$ on both sides. Write $\iota,\iota_\Pa$ for their inclusions. Since $\iota=j\iota_\Pa$, in shifted homology $\Psi_\Pa\iota_*=\iota_{\Pa,*}\Delta$. In the ordinary Borel convention we obtain
\[
 (Q s_\Pa^{-1})\iota_*(u)=\iota_{\Pa,*}(\Delta\cap u)
 \quad\text{after inverting } Q .
\]
Indeed \eqref{line} holds also in this convention. The factors in \cite[Theorem 10.2 and Corollary 10.3]{GKM} invert $1-x_i/x_j$ across blocks. Those of exponent zero can be inverted additionally. Their differential operator is the cap action of $\Delta$, so the displayed map has their normalization. When purity gives generation by fixed point classes the localized maps agree. Restricting to the fibre of the Borel base gives the localized ordinary isomorphism. The extension argument in \eqref{twoopens} uses the shifted convention, since the cap action on ordinary Borel homology is locally nilpotent.

For the adjoint form $\mathrm{PGL}_n$ divide by simultaneous translation by $z$ and remove the trivial central torus. In lattice terms the quotient by translation is disjointly represented by $n$ successive indices. Since $s_\Pa$ preserves index and commutes with this translation, passage to the quotient gives the same localized isomorphism, with $\prod x_i=1$. The assertion about the torus follows by using the complementary torus with last coordinate one in the construction. The same argument on the product uses the common scalar subgroup.

\section{Degrees, weights and translation support}\label{weights}
Write $g(X)=\dim(\widetilde O/O)$, adding the lengths for a product. With $W$ denoting homological weights, set
\[
 N_{d,e}(X)=\gr^W_{-k+e}H_k(X),\qquad k=2g(X)-d.
\]
The indices have been chosen so that they add under the shifted product of Theorem~\ref{a}. Properness of the stages gives $e\ge0$ for nonzero terms. Write $\Sigma(X)$ for the set of pairs with $N_{d,e}(X)\ne0$, and let $\epsilon(X)$ be the maximum second coordinate. Thus $\epsilon(X)=0$ means purity. For a character $x=(x_i)\in(\C^\times)^r$ let $\Sigma_x$ and $\epsilon_x$ use localization of these modules at $x$, as opposed to derived specialization. Denote by $\Pa(x)$ the partition by equal coordinates.

\begin{thm}\label{w}
For arbitrary branches,
\begin{equation}\label{mink}
 \Sigma_x(X)=\sum_{B\in\Pa(x)}\Sigma(X_B),\qquad
 \epsilon_x(X)=\sum_{B\in\Pa(x)}\epsilon(X_B),
\end{equation}
where the first sum is the Minkowski sum. In particular $\epsilon(X)\ge\sum_{B\in\Pa}\epsilon(X_B)$ for every partition. Moreover,
\begin{equation}\label{odd}
 \supp_\Lambda H_{\rm odd}(X)=
 \bigcup_{B\ \mathrm{minimal}\,:\ H_{\rm odd}(X_B)\ne0}
 \{x:x_i=x_j\text{ for }i,j\in B\}.
\end{equation}
The union is over inclusion-minimal subcollections. For each minimal such $B$ the odd homology in each index component of $X_B$ is finite-dimensional, and the degree-preserving translations act unipotently there.
\end{thm}

\begin{proof}\phantomsection\label{pw}
Homology in each degree is finite over $\Lambda$ by the finite covering chain model and extension of the index. Its weight subquotients are finite by Noetherianity. Only finitely many weights occur, since finitely many generators belong to a finite union of stages and translations preserve the weights. Supports are closed and invariant under simultaneous scaling of the $x_i$, by the index grading.

We show inductively that the support of every nonzero $N_{d,e}$ contains the entire scalar diagonal. For one branch this follows by scaling. In higher size take any point of the support. At a nonscalar point Theorem~\ref{a} gives a direct sum of localized external products for the equal-coordinate blocks. We used $g(X)=h+\sum_B g(X_B)$ and the twist $(h)$. An external product of finite modules survives at a closed point precisely when every factor survives at its projection, by reduction to the residue field. By induction every selection of nonzero factors therefore survives throughout the stratum with those blocks. Its closure contains the scalar diagonal. If the chosen point was scalar to start with, scaling suffices. This proves the induction and also \eqref{mink}, including the scalar case.

Every block has nonzero degree-zero homology. It follows that an odd term survives exactly when some block has odd homology. A subcollection with odd homology forces odd homology on each larger collection by the same product with singletons. This proves \eqref{odd}. At minimality the support over $\Lambda_0$ is just the augmentation point, so a power of the augmentation ideal kills the finite odd module in index zero. Translation gives the assertion for all indices.
\end{proof}

For example, if an impure diagonal is repeated on $m$ disjoint sets of branches, the resulting weight discrepancy is at least $m$. One may make the copies distinct by adding different high-order scalar series on the blocks. The pairwise orders between different copies do not enter the bound. More precisely, a class with $e>0$ in a block forces a piece with $me$ at every character constant on each copy and distinct between copies. This is a statement about the weights of ordinary homology without a comparison to an ideal.

\section{Finite quotients and a partition filtration}\label{quotients}
We now retain the homology on the diagonals, including the information lost on inverting translations. For this section let $H(X)$ mean ordinary homology or shifted equivariant Borel--Moore homology for any subset of the branch coordinates. Normalize by replacing $H_k(X)$ with $H_{k+2g}(X)(-g)$, so all gluing maps have degree and weight zero. The normalization will be understood in tensor products. Define
\[
 V(X)=H(X)\Big/\sum_{\Pa\ne\{[r]\}}s_\Pa H(X_\Pa),
 \qquad F_p H(X)=\sum_{|\Pa|\ge p}s_\Pa H(X_\Pa),
 \qquad [r]=\{1,\ldots,r\}.
\]
By Lemma~\ref{composition} only bipartitions are needed in the first sum. Keep all indices in $V$ and write $V^0$ for total index zero. The quotient uses images of proper partitions. Chen's primitive part \cite[(1), \S4.2]{Chen} is defined by a different operation involving lattice invariants in cohomology.

\begin{thm}\label{f}
There are natural graded isomorphisms of translation modules with weights
\begin{equation}\label{fil}
 F_p H(X)/F_{p+1}H(X)
 \ \simeq\ \bigoplus_{|\Pa|=p}\ \bigotimes_{B\in\Pa} V(X_B).
\end{equation}
In each $V(X_B)$ the internal degree-zero translations act unipotently. In ordinary homology $V^0(X_B)$ is finite-dimensional. In the equivariant case it is finite over the remaining polynomial ring of torus parameters.

For split branches the ordinary quotient has Euler characteristic
\begin{equation}\label{trees}
 \sum_k(-1)^k\dim V^0_k(X)=
 \sum_{\tau\ \mathrm{spanning\ tree\ on}\ [r]}\prod_{\{i,j\}\in\tau}d_{ij}.
\end{equation}
Consequently odd homology occurs if and only if some subcollection has total ordinary quotient dimension strictly greater than its weighted tree count.
\end{thm}

\begin{proof}[Proof of the filtration in Theorem~\ref{f}]\phantomsection\label{pf}
Finiteness over the translation ring with the indicated polynomial variables follows from \eqref{cov} and the Borel sequence, as detailed in \S\ref{ideal}. For every proper partition inverting its $Q$ kills $V$, by Theorem~\ref{a}. At a nonscalar point the partition by equal coordinates therefore excludes that point from the support. Consequently a power of the augmentation ideal of $\C[\Gamma_0]$ kills the quotient. Splitting off one free variable for the index proves the asserted finiteness and unipotence. This includes the case of a disconnected curve germ, when separating components with $h=0$ gives zero quotient.

The maps $s_\Pa$ induce a surjection from the right of \eqref{fil} onto the left by refinement, K\"unneth and right exactness of tensor product. Fix a partition $\Pa$ with $p$ blocks and invert $Q_\Pa$ and all other cross differences of translations, writing the subscript to indicate the partition. The only surviving summand on the right is the one for $\Pa$. Indeed any different partition of that size joins two blocks of $\Pa$, and the corresponding difference acts nilpotently there. 

After this inversion the image of $F_{p+1}$ is the sum of the images of the strict refinements of $\Pa$. To see this take any partition $\mathcal R$ of size greater than $p$ which does not refine $\Pa$. Its quotient by its own strict refinements is a quotient of $\bigotimes_{D\in\mathcal R}V(X_D)$, which vanishes at this localization. Thus its image is generated there by those of its strict refinements. Induct down from the discrete partition. Since $s_\Pa$ is invertible here, \eqref{trans} now identifies the localized layer with exactly the localized tensor of the block quotients. Localization is injective on this tensor by the independent Laurent variables for block indices. Projecting any relation to each summand in this way proves injectivity. All maps are strict for weights, giving the stated filtration.
\end{proof}

\subsection*{Forgetting a coordinate after taking the quotient}
We need a compatibility beyond the filtration formula. In the diagram of partitions ordered from fine to coarse the arrows on $H$ are the inner gluing maps, and the one-block object is $H(X)$. Form its augmented chain complex. Degree zero is $H(X)$. In degree $l>0$ take one copy of $H(X_{\mathcal R_0})$ for each strict chain
\[
 \mathcal R_0<\dots<\mathcal R_{l-1}<\{[r]\}.
\]
Use alternating deletions among the first $l$ objects, applying the diagram map when deleting the first one. The complex has homology $V(X)$ in degree zero and zero in higher degrees. Indeed filter each object by the number of blocks in the refinements contributing to it. By \eqref{fil} on the blocks and \eqref{trans}, a graded summand indexed by $\mathcal R$ is constant with value $\bigotimes_{D\in\mathcal R}V(X_D)$ on coarsenings of $\mathcal R$ and zero elsewhere. For proper $\mathcal R$ the resulting augmented complex is contractible by its initial object $\mathcal R$. For the one-block partition only degree zero remains.

Let $A$ be the quotient $V^0$ for some set of torus coordinates, and $B$ that for the set with $y$ removed. The Gysin sequence gives
\begin{equation}\label{descend}
 \cdots\longrightarrow A_{i+2}\xrightarrow{y}A_i
 \longrightarrow B_i\longrightarrow A_{i+1}\xrightarrow{y}A_{i-1}\longrightarrow\cdots
\end{equation}
with twists suppressed. In fact this sequence holds before taking the quotient on each object, by the Gysin sequence of the character line over the finite mixed spaces and stabilization. All the arrows of the partition diagram commute with it. The transfers are oriented bundle transfers over the same base, the gluing maps are equivariant and the inverses to central inclusions are natural for the sequences. Taking the complexes just described gives a double complex with exact columns. It is bounded in the partition direction, so computing first in that direction proves \eqref{descend}. This step avoids any assumption that taking the quotient is exact on arbitrary sequences.

\begin{proof}[Proof of the tree formula in Theorem~\ref{f}]\phantomsection\label{ptree}
At each step of \eqref{descend} tensor with the fraction field in the remaining variables, keeping just parity. The signed dimension of $B$ over that field is the signed rank of $A$ over the field with $y$ adjoined. Indeed the free summands over the one-variable polynomial ring contribute with their parity, and on torsion summands the kernel and cokernel of $y$ cancel. Thus the desired Euler characteristic equals the signed $S$-rank in full equivariant homology.

For split branches, invert all root differences in $S$. Fixed point pushforward then identifies the equivariant module with the Laurent ring over the localized coefficients. By \eqref{line}, on these coordinates each gluing image is the principal ideal of $Q_\Pa$, since $\Delta_\Pa$ is invertible. All degrees are even. In total index zero divide out the free common index variable by using ratios $x_i/x_r$ and setting $x_r=1$. Each image can be brought to index zero by a Laurent unit. After the change $z_i=x_i/x_r-1$, $z_r=0$, the required rank is the dimension of the quotient by
\begin{equation}\label{cut}
 \left(\prod_{i\in B,\ j\notin B}(z_i-z_j)^{d_{ij}}
 \ :\ \varnothing\ne B\subsetneq [r]\right).
\end{equation}
It is supported at the origin, so the Laurent inversion does not change it. For a disconnected graph this ideal is the unit ideal.

For completeness, take a spanning list of linear forms on a vector space and the ideal of products of sublists whose deletion leaves a nonspanning list. Its colength is the number of bases. For the upper bound reduce modulo a nonzero form $l$ from the list. The quotient gives the problem for the contracted list, obtained by restriction to $l=0$. The colon by $l$ contains the ideal for the deleted list. This gives the deletion and contraction upper bound by induction, with zero forms discarded, the nonspanning case giving zero, and the empty list in dimension zero giving one. For the reverse inequality translate the forms by generic constants. The translated products vanish on the distinct intersection points determined by the bases, since every basis meets each deleted sublist. Taking highest-degree terms gives an initial ideal containing the original products, proving the bound. For the list of differences with $d_{ij}$ copies of each edge, deletion destroys spanning precisely when it contains a cut. Its bases are the spanning trees with a choice of copy on each edge. This gives \eqref{trees}. Figure~\ref{treesfig} illustrates the cut ideal for a double edge.

An odd quotient on any subcollection forces odd homology by injection of its block with the other branches as singletons. Conversely \eqref{fil} shows that even quotients on all subcollections imply even homology. The difference between total dimension and signed dimension is twice the odd dimension, which proves the last assertion of Theorem~\ref{f}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, font=\small]
\fill[pale!65,rounded corners=3pt] (0,0) rectangle (15.2,3.85);
\foreach \x/\weight/\edges in {1.61/2/1,4.65/2/2,7.69/1/3}{
 \begin{scope}[shift={(\x,1.35)}]
 \draw[gray!65,densely dotted] (-1,0)--(1,0)--(0,1.71)--cycle;
 \ifnum\edges<3
 \draw[ochre,thick] (-1,.045)--(1,.045);
 \draw[ochre,thick] (-1,-.045)--(1,-.045);
 \node[ochre,above] at (0,.10) {$2$};
 \fi
 \ifnum\edges=2\else
 \draw[sea,very thick] (-1,0)--(0,1.71) node[midway,above left] {$1$};\fi
 \ifnum\edges=1\else
 \draw[sea,very thick] (1,0)--(0,1.71) node[midway,above right] {$1$};\fi
 \foreach \a/\b/\c in {-1/0/1,1/0/2,0/1.71/3}
   \node[draw=sea,circle,fill=white,inner sep=2pt] at (\a,\b) {\c};
 \node at (0,-.81) {weight $\weight$};
 \end{scope}
}
\draw[sea!28] (9.36,.33)--(9.36,3.52);
\node[sea] at (12.28,3.24) {$u=z_1,\ v=z_2,\ z_3=0$};
\node at (12.28,2.44) {$(u-v)^2 u,\ (u-v)^2 v,\ uv$};
\node at (12.28,1.65) {$uv=0,\quad u^3=v^3=0$};
\node[sea] at (12.28,.7) {Basis $\quad 1,\ u,\ v,\ u^2,\ v^2$};
\end{tikzpicture}
\caption{For the three branches $0,z^2,z$ the double edge joins $1$ and $2$. Choosing one of its two copies gives the first two trees weight two each. On the right, the three cut products leave five basis elements. These compute the equivariant rank of the quotient, hence its ordinary Euler characteristic.}\label{treesfig}
\end{figure}
\subsection*{A six-branch calculation}
Consider $a_i=c_i z^{w_i}$ with different nonzero $c_i$ and $w=(6,6,4,4,2,2)$. The edge weights are $\min(w_i,w_j)$. The weighted Laplacian has nonzero eigenvalues $24,20,20,12,12$, by taking differences within the three pairs and then working with vectors constant on each pair. Thus the one-block quotient has Euler characteristic
\[
 \frac{24\cdot20^2\cdot12^2}{6}=230\,400 .
\]
The six-entry obstruction of \cite[Theorem A]{Six} gives odd homology for this fibre. The tree calculation gives its Euler characteristic in the one-block quotient. Removing a branch of weight $6,4,2$ gives respectively $5\,120$, $6\,400$, $14\,256$ by the same cofactor calculation. These four numbers give thresholds for total dimension, independent of the leading coefficients. If all five-branch deletions are even, the entire odd homology in index zero comes from the one-block quotient. If a deletion has odd homology, the odd part in each index of the six-branch fibre is infinite-dimensional. Indeed one can tensor a nonzero odd class on the deletion with a singleton and vary the two indices with fixed sum. Lemma~\ref{composition} preserves their linear independence.

\section{Comparison with the pair ideals}\label{ideal}
For the rest of the paper assume the eigenvalues are split. Write $R=\Lambda\otimes_\C S$ and $M=H_*^T(X)$ in shifted equivariant Borel--Moore homology. Set
\[
 I=\bigcap_{i<j}(x_i-x_j,y_i-y_j)^{d_{ij}}\subset R,\qquad
 \Delta_{\rm all}=\prod_{i<j}(y_i-y_j)^{d_{ij}} .
\]
Scaling the inverse of fixed point pushforward by $\Delta_{\rm all}$ over $\operatorname{Frac}(S)$ gives a map
\begin{equation}\label{rho}
 0\longrightarrow K\longrightarrow M\xrightarrow{\rho}I
 \longrightarrow C\longrightarrow0 .
\end{equation}
We recall the justification below. In the target give $y$-degree $j$ homological degree $2(g-j)$. Write $D_B$ for the joint diagonal defined by the prime
\[
 \p_B=(x_i-x_j,y_i-y_j:i,j\in B)\subset R .
\]
Subscripts on modules denote the same constructions for the indicated branches. We use $\pd$ for projective dimension.

\begin{thm}\label{e}
For each $L=K,C$ separately one has
\begin{equation}\label{supp}
 \supp_R L=\bigcup_{B\ \mathrm{minimal}\,:\ L_B\ne0}D_B.
\end{equation}
All such $B$ have at least five elements. At a point $p$ group the indices by equality of the ordered pairs $(x_i,y_i)$, with resulting partition $\pi$. Then
\begin{equation}\label{pd}
 \pd_{R_p}M_p=\sum_{B\in\pi}\pd_{R_B}M_B,\qquad
 R_B=\C[x_i^{\pm1},y_i:i\in B].
\end{equation}
The same holds for $I$. More precisely the local Betti polynomials multiply, using the Betti polynomials of the factors at the generic points of their full joint diagonals.

The map $\rho$ is an isomorphism if and only if for every $B$ with $k=|B|\ge5$,
\begin{equation}\label{criterion}
 \pd_{R_{\p_B}} M_{\p_B} \ \le\ 2k-4 .
\end{equation}
At a minimal failure of comparison the value is $2k-2$ if $K_B\ne0$, and $2k-3$ otherwise. In particular $\pd_R M\le6$ implies comparison in arbitrary size.
\end{thm}

\subsection*{The vertical calculation}
The modules here are finite over $R$. For $M$ take the spectral sequence over finite Borel bases, with the base indexed by its dual degrees after shifting. In the limit its second page is $S\otimes H_*(X)$ with the cap action and with only finitely many fibre degrees. This gives finiteness by \eqref{cov} and the Noetherian property. Explicitly one lifts finite homogeneous generators of the last page, increasing the filtration at each subtraction, which terminates in each fixed total degree. The bounded fibre degrees also bound the page of stabilization.

Localizing away from interblock differences $y_i-y_j$ reduces $M$ to the external product of the block modules by pushforward from the subtorus fixed locus. Indeed the subtorus constant on each block fixes exactly the direct sums of block lattices. The algebra of constant diagonal endomorphisms preserving a lattice is a unital subalgebra of $\C^r$, hence the functions constant on a partition. Its units form the stabilizer. Outside the fixed locus some inverted difference therefore vanishes on the stabilizer. Torus localization applies on each projective stage. The equivariant external product follows using product bases and cofinal product bounds.

In particular at a height-one prime of $S$ the only possible nonsingleton is one pair. There the equal-valuation formula of Kivinen \cite[Theorem 3.15]{Ki} gives the indicated pair power after scaling. One can subtract a scalar and divide by a unit to put that pair in the form $(0,z^{d_{ij}})$, then add a common scalar multiple of $z^{d_{ij}}$. At order zero the lattice already splits. Intersecting over height one gives $I$, as in Turner's argument \cite[Theorem 3.1]{Tu}. Indeed coefficients are regular by normality of $S$, and each pair power is primary with radical contracting to the corresponding root prime. This proves \eqref{rho}, identifies $K$ with $S$-torsion, and gives an isomorphism whenever $M$ is free over $S$, by intersection in a free basis.

Through four branches Chen's affine paving \cite{Ch4} gives the needed freeness. For smaller sizes one can add split scalar-separated branches and take a component. Even homology collapses the Borel sequence by parity and lifting a basis gives freeness over $S$.

\subsection*{Simultaneous localization}
\begin{proof}[Proof of Theorem~\ref{e}]\phantomsection\label{pe}
First separate different $x$ values by Theorem~\ref{a}, then separate different $y$ values in each resulting block by torus localization. The ideals become external products also, since a cross pair power becomes the unit ideal and intersections in independent variables are tensor products. For the first separation we have
\begin{equation}\label{commute}
 \rho s_\Pa=Q\,\rho_\Pa ,
\end{equation}
where $\rho_\Pa$ is the external product. Indeed this follows from \eqref{line} over $\operatorname{Frac}(S)$ since $\Delta_{\rm all}$ is $\Delta$ times the internal factors. The target is torsion-free, hence the equality holds there before localization. For the second separation the corresponding multiplier is the product of the cross $y$ differences with their powers. Both are units in the respective localizations. This argument at a prime uses equality in its residue field.

For a block, the action of the scalar torus is trivial, and translation in the total index is free in the sense that the index pieces are translates of index zero. Thus $M_B$ is obtained by extension by one polynomial and one invertible Laurent variable from a finite module over
\[
 R_B^0=\C[(x_i/x_b)^{\pm1},y_i-y_b:i\in B\setminus\{b\}]
 \quad (b\in B).
\]
The same holds for $I_B,K_B,C_B$ since the map respects both splittings. A shift of the reference index by $g(X_B)$ on the fixed points only changes the free Laurent factor by a unit. Consequently the vanishing or nonvanishing of any of these modules along the full joint diagonal is uniform.

At a point with blocks $\pi$ a kernel survives precisely when a block kernel survives, and a cokernel survives precisely when a block cokernel survives. For kernels, tensor the individual injections into the source modules over $\C$ and use flatness over the field. For cokernels project onto the cokernel in one factor tensored with all the other targets. All source and target blocks have full support since they have rank one. The tensor tests at a point follow by extension to its residue field and Nakayama's lemma. If all the localized maps are injective, or all surjective, the same is true of their external product, by first localizing each factor at the contracted prime.

An inclusion-minimal nonzero defect therefore has support confined to its full diagonal and occupies that entire diagonal. For any larger collection it persists at a general point of the same diagonal by separating the other indices, hence on its closure. This proves \eqref{supp}.

Take minimal resolutions over the local rings of $R_B^0$ at the points with ratios one and differences zero. Extend scalars, tensor the resolutions over $\C$ and localize at $p$. All differential entries belong to its maximal ideal, so the resolution remains minimal. This gives the Betti product, with local polynomial $\sum_j\dim_{\kappa(p)}\Tor_j^{R_p}(M_p,\kappa(p))\,t^j$. It gives the local dimension sum using the generic full diagonals of the factors.

To see that each such value is the global projective dimension on the block, the locus where projective dimension is at least a given number is closed by finite free resolutions locally. Induct on the size of the block. On every stratum with more than one joint value the local Betti formula makes the dimensions constant, and the closure meets the full diagonal. The dimension on the latter is constant by the scalar splittings. Hence it attains the maximum, proving \eqref{pd}.

Finally work at $\p_B$, of height $d=2k-2$. All other indices split off. The ideal has depth at least two here. In fact a quotient by an intersection of the pair powers embeds in the sum of their quotients, whose associated primes have height two. The localized quotient thus has positive depth if nonzero, and the ideal has depth at least two by the depth lemma. This proves necessity of \eqref{criterion} by Auslander--Buchsbaum. At a minimal failure, each nonzero defect has finite length in this localization by \eqref{supp}. A nonzero kernel gives a socle in the source, hence depth zero. With kernel zero and cokernel nonzero the source has depth one by the depth lemma. These are the two claimed values, both excluded by \eqref{criterion}. The smallest possible value at a failure is seven.
\end{proof}

\subsection*{A test on finite modules}
Write $U_B=V^0(X_B)$ for the full equivariant quotient of \S\ref{quotients} and $L_B=V^0(X_B)$ for its ordinary version for this corollary and the next section. Use $I_B$ in its own Laurent ring. For a partition $\mathcal R$ of $B$ let $Q_\mathcal R$ use just the cross pairs in $B$, and put
\[
 A_B=\left(
 I_B\Big/\sum_{|\mathcal R|\ge2} Q_\mathcal R
       \bigotimes_{D\in\mathcal R}I_D
 \right)_{\sum\deg_x=g(X_B)} .
\]
The indicated Laurent degree is index zero, since the reference fixed point $\widetilde O_B$ has index $-g(X_B)$. Use the normalized homological grading of \S\ref{quotients}. The induced comparison $U_B\to A_B$ is a map of finite $S_B=\C[y_i:i\in B]$-modules.

\begin{cor}\label{finite}
In the split case $L_B$ is even if and only if $U_B$ is free over $S_B$. The following conditions are equivalent.
\begin{enumerate}
\item $\rho$ is an isomorphism.
\item $U_B\to A_B$ is an isomorphism for every nonempty subcollection $B$.
\end{enumerate}
If comparison holds on the proper subcollections of $B$, then in index zero the kernel and cokernel of $\rho_B$ are those of $U_B\to A_B$. After removing the free scalar variable $y_b$, both are finite-dimensional.
\end{cor}
\begin{proof}
If the last term obtained by forgetting torus coordinates is even, \eqref{descend} forces the preceding module to be even, since its odd groups are images of groups two degrees higher and vanish in sufficiently high degree. The same sequence then forces injectivity of the forgotten variable and gives the quotient by that variable. Iteration gives a regular sequence of all variables, hence freeness by lifting a homogeneous basis. Conversely a free $U_B$ has even generators by the fixed point calculation in the proof of \eqref{trees}. Successive division gives evenness of $L_B$.

The ideal modules themselves satisfy the proof of \eqref{fil}, with arrows given by multiplication by the appropriate $Q$. Indeed these products land in the required intersections, compose under refinement and are invertible after inverting cross differences of translations. Block index translations again act independently. In particular the ideal quotients are supported on the scalar translation diagonal and are finite over the parameter ring in index zero. By \eqref{commute} comparison is a map between the two filtrations. If it holds on all proper subcollections, their induced quotient maps are isomorphisms as well, since comparison intertwines the images of every partition there. Thus it is an isomorphism on the second filtered part for $B$ by \eqref{fil}. The kernel and cokernel are precisely those on the first quotient. Finiteness after scalar removal follows from \eqref{supp} and the index and scalar splittings. This proves sufficiency by induction. Necessity follows from \eqref{supp}, which implies comparison on every subcollection.
\end{proof}

\section{The weight polynomial of the finite quotient}\label{hilbert}
Keeping weights in the proof of \eqref{trees} gives more information. We use the normalization of \S\ref{quotients}, so weight $w$ in degree $i$ before normalization becomes $w+2g$ in degree $i-2g$. For an index-zero quotient $D$ put
\[
 E(D;v)=\sum_{k,w}(-1)^k v^w\dim\gr^W_w D_k.
\]
This is a finite Laurent polynomial in ordinary homology. In equivariant homology it is a Laurent series bounded below, with finite coefficients, by finite generation over variables of weight two. Let $H_B(q,t)$ be the bigraded Hilbert series of the intersection of pair powers on $B$ in the \emph{polynomial} ring, counting the $x$ and $y$ degrees respectively.

\begin{thm}\label{hilb}
For the full branch set let $U,L$ be the equivariant and ordinary index-zero quotients as in Corollary~\ref{finite}. For every split input,
\[
 E(L;v)=(1-v^2)^r E(U;v).
\]
If $\rho$ is an isomorphism, then with $t=v^2$ one has
\begin{equation}\label{mob}
 E(L;v)=(1-t)^r
 \left[(1-q)\sum_\Pa (-1)^{|\Pa|-1}(|\Pa|-1)!\,
 q^{h(\Pa)}\prod_{B\in\Pa} H_B(q,t)\right]_{q=1}.
\end{equation}
The bracket is regular at $q=1$ even without comparison. Its value is the vertical Hilbert series of $A_{[r]}$.
\end{thm}

\begin{proof}\phantomsection\label{ph}
The $y$ map in \eqref{descend} has source twisted by $(-1)$, adding two to the weight. The Gysin sequence with twists and the filtered construction of its maps give strictness for the weights on the diagram complexes and their quotients. More explicitly, the kernel and cokernel of the $y$ map contribute in opposite parities relative to its source and target. Taking the signed weight series gives a factor $1-v^2$ per coordinate. All the maps in shifted homology have the required mixed structures by the graph argument in \S\ref{cover}. This proves the first identity.

Use the ideal filtration from Corollary~\ref{finite} over the polynomial ring. The same proof works because additive differences $x_i-x_b$ leave a free polynomial variable for simultaneous translation in each block. Each cross factor is monic up to sign in a block variable. The quotient by proper gluing images is supported on equal horizontal coordinates. After removing the free variable $x_b$, its remaining horizontal directions are nilpotent and the module is finite over $S_B$. Denote its bigraded Hilbert series by $a_B(q,t)$. Inverting all the $x_i$ amounts here to inverting $x_b$ since the other $x_i$ differ from it by nilpotents. Adjusting each horizontal degree to $g(X_B)$ by the free Laurent variable shows that $a_B(1,t)$ is the Hilbert series of $A_B$.

The map from the product for $\Pa$ multiplies by $Q_\Pa$ of bidegree $(h(\Pa),0)$. The layers give
\[
 q^{-g}H_{[r]}(q,t)=
 \sum_\Pa\prod_{B\in\Pa}
 \frac{q^{-g(X_B)}a_B(q,t)}{1-q}.
\]
M\"obius inversion on the partition lattice gives the bracket in \eqref{mob} before evaluation as $a_{[r]}(q,t)$. In particular the cancellation is polynomial in $q$. Under comparison the normalized equivariant groups are even, with weight $2j$ in vertical degree $j$, by fixed point localization and scaling with the indicated Tate twists. For instance $\Delta_{\rm all}$ shifts the fixed point grading by $-2g$, exactly the normalization used here. Their quotient has the same weight rule. Apply Corollary~\ref{finite} and the first identity.
\end{proof}

For two branches of contact $d\ge1$ the ideal is $(x_1-x_2,y_1-y_2)^d$. Removing the image of the two singletons divides out the subideal generated by $(x_1-x_2)^d$. The remaining generators in horizontal degrees $0,\dots,d-1$ have vertical degrees $d,\dots,1$, respectively. Hence $E(L;v)=t+\cdots+t^d$. In particular \eqref{trees} gives the sum of the coefficients, whereas \eqref{mob} distinguishes their degrees.

\subsection*{The question left on the diagonal}
Theorem~\ref{e} separates the comparison problem from freeness over $S$. For example a failure on five branches must have local projective dimension seven or eight over the joint ring. If comparison holds on all five-branch subcollections, a first failure at six requires nine or ten. All these tests concern the source of \eqref{rho}. The depths of the pair powers alone cannot exclude the two possibilities.

\smallskip
\noindent\textbf{Question.} For every regular integral split diagonal over $\C((z))$, is the scaled fixed point map $\rho$ an isomorphism, including when ordinary affine Springer homology has odd degrees?

\end{document}